\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[hmargin=27mm,vmargin=26mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{amssymb,mathtools,enumitem,booktabs,xurl,needspace}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksdepth=2,
  pdftitle={First representatives in finite ordered graphs and the consistency of Peano arithmetic},
  pdfauthor={Andreas Weiermann},
  pdfsubject={Proof theory and first-order arithmetic},
  pdfkeywords={Peano arithmetic, consistency, incompleteness, ordered graphs}]{hyperref}
\date{30 December 2026}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem*{mainthm}{Main theorem}
\newtheorem*{adjlem}{Adjacent-block lemma}
\theoremstyle{definition}
\newtheorem*{principle}{The graph principle}
\setlist{itemsep=3pt,parsep=0pt,topsep=5pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2em}
\newcommand{\PA}{\mathsf{PA}}
\newcommand{\Th}{\mathsf{T}}
\newcommand{\Con}{\mathrm{Con}}
\newcommand{\Gr}{\mathsf{G}}
\newcommand{\OK}{\mathsf{Good}}
\newcommand{\NN}{\mathbb N}
\newcommand{\qr}{\operatorname{qr}}
\newcommand{\Fail}{\mathsf{Fail}}
\newcommand{\bit}{\operatorname{bit}}
\newcommand{\Succ}{\operatorname{Succ}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\row}{\Gamma^-}
\newcommand{\aaat}{\bar a}
\newcommand{\jj}{\mathbf j}

\title[Ordered graphs and the consistency of PA]{First representatives in finite ordered graphs and the consistency of Peano arithmetic}
\author{Andreas Weiermann}
\address{Department of Mathematics: Analysis, Logic and Discrete Mathematics,
  Ghent University, Krijgslaan 297 S8, 9000 Ghent, Belgium}
\email{Andreas.Weiermann@UGent.be}

\begin{document}

\begin{abstract}
Consider a chain of finite ordered graphs in which later stages may
insert vertices below earlier ones. Each tuple has a pattern recording
its atomic diagram and, recursively, the patterns of its one-point
extensions at prescribed stages. We require that shifting a block of
stages by one preserve the first vertex realizing each pattern.
Together with an extension condition on neighbourhoods and a primitive
recursive size bound, this gives a $\Pi^0_1$ sentence that Peano
arithmetic proves equivalent to $\Con(\PA)$. The first vertices supply least
witnesses for a finite evaluation of formulas. Conversely, an
arithmetized Henkin model supplies the finite graphs.
\end{abstract}
\maketitle

\section*{Introduction}
Suppose two stages of an ordered graph realize the same patterns over
the vertices already named. A new point may still occur below every
old point of its pattern. This matters when an existential quantifier
is followed by a test that its witness is least. The existential
quantifier selects a vertex at one stage, while the test looks for a
smaller vertex at the next.

We study chains for which the first representative of each pattern
survives this change of stage. The other requirement concerns the
lower neighbourhood of a vertex. Enlarging that neighbourhood by
any subset of the current stage must give the lower neighbourhood
of a vertex at the next stage. These two requirements give the
sentence $\Gr$ defined in Section~\ref{sec:graph}.

\begin{mainthm}
The sentence $\Gr$ is true in the standard natural numbers, and
\[
                \PA\vdash\Gr\longleftrightarrow\Con(\PA).
\]
\end{mainthm}

One familiar way to express consistency is to ask for finite
approximations to models at every depth. For example, Shelah
\cite[p.~148]{Sh} describes such an equivalence for $\PA$ using
$n$-models of finite fragments. The point here is that the finite
test can be stated entirely in terms of graphs. It inspects no
formulas or proofs. Lower neighbourhoods code pairs and computations,
and a comparison of adjacent blocks of stages supplies least
witnesses even when later stages insert new points below old ones.

The patterns are bounded-depth Ehrenfeucht--Fra\"iss\'e types,
with a prescribed domain for each successive move. Matching the
sets of types suffices to preserve truth under a change of stages.
Matching their first representatives also lets us choose a witness
that survives the test for minimality at the next stage.
Section~\ref{sec:stage} illustrates the distinction on twelve
vertices. The size bound makes the search primitive recursive.
Its rate of growth plays no role in the unprovability argument.

Shelah's proposal in \cite[\S3]{Sh} concerns a choice function on
chains of universal end extensions. It motivated the present question.
Here the order itself chooses the representatives. An unpublished
companion \cite{Companion} announces that the version comparing only
sets of types is provable in $\PA$, and that under the extension
condition a single comparison of first representatives without
parameters at depth $N-2$ suffices for the reduction. The announced
bound for extracting a witness of length $n\ge3$ is $N=5n-5$.
The proofs here are independent of these announcements.

\section{A finite ordered-graph principle}\label{sec:graph}
Let $V$ be the vertex set of a finite simple graph, linearly ordered
with least vertex $0$. Write $\row(v)$ for the set of its neighbours
strictly below $v$. All neighbourhoods in a finite graph are computed
in the \emph{final} graph. We use a chain of $n$ strict steps
\[
           \{0\}=B_0\subsetneq B_1\subsetneq\cdots
                      \subsetneq B_n=V.
\]
We allow later sets to insert points below older ones. A step must
realize every pattern of earlier neighbours and must allow an existing
neighbourhood to be enlarged. Precisely, require
\begin{equation}\label{eq:graph}
 \forall e\in B_i\ \forall U\subseteq B_i\ \exists d\in B_{i+1}
 \quad \bigl(\max B_i<d\ \land\ \row(d)=\row(e)\cup U\bigr)
 \qquad (i<n).
\end{equation}
Taking $e=0$ gives every subset of $B_i$. The case of singleton
$U$ with arbitrary $e$ will be particularly useful.

\subsection{Patterns and first representatives}
Tuples may have repetitions and may be empty. For a tuple $\aaat$,
write $P_0(\aaat)$ for the three Boolean matrices of equality, order
and adjacency on $(0,\aaat)$. Define a pattern of depth $h+1$ by
\begin{equation}\label{eq:profile}
 P_{h+1}(\aaat;X_0,\ldots,X_h)
 =\bigl(P_0(\aaat),\{P_h(\aaat,b;X_1,\ldots,X_h):b\in X_0\}\bigr).
\end{equation}
Repeated occurrences of a pattern in this set count only once.
For $i<j_0<\cdots<j_h\le n$, $\aaat\in B_i^p$, form the partial map
\begin{equation}\label{eq:min}
 M(\aaat;\jj)(\sigma)
   =\min\{b\in B_{j_0}:
        P_h(\aaat,b;B_{j_1},\ldots,B_{j_h})=\sigma\}.
\end{equation}

Here $\jj=(j_0,\ldots,j_h)$. There is no value when the set
is empty. Equality of partial maps means equality of their domains
and of the actual vertices returned on those domains.

\subsection{Comparing adjacent blocks}\label{sec:adjacent}
For every $i,p,h\ge0$ with $p+h<n$ and $i+h+2\le n$, and every
$\aaat\in B_i^p$, require
\begin{equation}\label{eq:invar}
       M(\aaat;i+1,\ldots,i+h+1)
       =M(\aaat;i+2,\ldots,i+h+2).
\end{equation}
Thus one shifts the block of length $h+1$ forward by a single stage,
keeping the parameters fixed. At depth zero this compares the first
point of each order and adjacency pattern relative to $\aaat$ and
zero. At depth one it also compares the first points with specified
sets of one-vertex continuations.

\begin{adjlem}
For each finite chain, \eqref{eq:invar} is equivalent in $\PA$ to
the following condition. For every $i,p,h$ with $p+h<n$ and every
$\aaat\in B_i^p$, the partial map $M(\aaat;\jj)$ is independent of
the increasing list $\jj$ of $h+1$ indices strictly after $i$.
No extension assumption on the graph is needed.
\end{adjlem}
\begin{proof}
Independence gives \eqref{eq:invar}. Conversely, use induction on
$h$, simultaneously for all bases and tuple lengths. First, all
consecutive blocks of the required length after $i$ agree. Compare
blocks starting at $s$ and $s+1$ by applying \eqref{eq:invar} at
base $s-1$. The original tuple still belongs to $B_{s-1}^p$.
This proves the assertion at $h=0$.

For $h>0$ fix $i<j_0<\cdots<j_h\le n$. For each $b\in B_{j_0}$
the pattern $P_h(\aaat,b;B_{j_1},\ldots,B_{j_h})$ consists of
the atomic record and a set of child patterns. This set is the
domain of
\[
                     M((\aaat,b);j_1,\ldots,j_h).
\]
Apply the induction hypothesis at base $j_0$, since
$(p+1)+(h-1)=p+h<n$. We may replace the tail by
$j_0+1,\ldots,j_0+h$, as $j_0+h\le j_h$. Every candidate has
the same pattern after replacement and the candidate set is
unchanged. Thus the original map equals that for a consecutive
block. The first step now finishes the proof. All comparisons
are finite table computations.
\end{proof}

Equivalently, for every two-colouring of the patterns one can ask
that the first vertex coloured red be unchanged, using a separate
value for absence. A singleton red class recovers each entry of
\eqref{eq:min}. Conversely take the least among the available red
representatives.

\subsection{An explicit bound}
For $n\ge1$ put $\ell_n=3(n+1)^2$ and set
\begin{align}
  t_0(n)&=2^{\ell_n},&
  t_{r+1}(n)&=2^{\ell_n+t_r(n)},\label{eq:t}\\
  m_0(n)&=1,&
  m_{i+1}(n)&=m_i(n)+m_i(n)2^{m_i(n)}+n^2m_i(n)^n t_n(n).\label{eq:m}
\end{align}

There are at most $t_r(n)$ depth-$r$ patterns on $p$
entries when $p+r\le n$. We use the following coding throughout. At arity $p$,
include zero in slot~$0$, put the tuple in slots $1,\ldots,p$ and
pad each of the three matrices with zeros to side $n+1$. Read
equality, order and adjacency in that order, each in row order,
starting at the low bit. Let $a$ be this $\ell_n$-bit integer.
At depth zero use $a$. At depth $r+1$ use
\[
                   a+2^{\ell_n}\sum_{w\in W}2^w ,
\]
where $W\subseteq\{0,\ldots,t_r(n)-1\}$ is the set of child codes.
Table entries are indexed by $n,p,r$ as well as by the tuple and
the list. Even the padded equality matrix distinguishes the active
slots, since its diagonal is one exactly at $0,\ldots,p$.

At each fixed arity and depth, codes of two patterns agree exactly
when the patterns agree. At depth zero this follows by reading
off the three matrices. At the next depth the low bits recover the
atomic part, and the other bits recover the child set by induction
at arity $p+1$. A code can represent many tuples, and some integers
below $t_r(n)$ represent no pattern. No decoding of a tuple from a
pattern is used.

\begin{principle}
$\Gr$ asserts that for every $n\ge1$ there is an ordered graph on
at most $m_n(n)$ vertices with a chain as above satisfying
\eqref{eq:graph} and~\eqref{eq:invar}.
\end{principle}
\subsection{Arithmetical formulation}\label{sec:code}
Relabel the vertices in increasing order and accept $n=0$ by
convention. For $n\ge1$ a deterministic search computes
\eqref{eq:t}--\eqref{eq:m} by two recursions of length $n$.
Exponentiation with base two is iteration of doubling.
For each $1\le s\le m_n(n)$ enumerate all bit strings of lengths
$\binom{s}{2}$ and $(n+1)s$ in pairs. They describe all edge and
stage tables on $\{0,\ldots,s-1\}$. Check the chain conditions and
test~\eqref{eq:graph} by running through $e$, the at most $2^s$
subset masks and the possible witnesses $d$.

For a valid chain, tabulate the patterns in increasing order of
depth. At arity $p$ and depth $r$ with $p+r\le n$, at most
$s^p(n+1)^r$ tuple and list pairs need be examined. At depth zero
read the matrices. At the next depth scan the first stage of the
list, setting the bit of each child code found in the preceding
table for the tail. Induction on the scanned prefix shows that
the set bits record exactly the codes seen so far, even with
repetitions. Induction on depth now gives~\eqref{eq:profile}.
A scan in vertex order records the first occurrence of each code
and thus computes~\eqref{eq:min}, including absence. Compare the
resulting tables as in~\eqref{eq:invar}.

Write $\operatorname{Check}(n,g)$ for this test of a candidate $g$.
All the loops have primitive recursive bounds computed from the
input. By induction on each loop counter $\PA$ proves existence
and uniqueness of the successive states and the table properties
just described. The search stops at the first passing candidate
or rejects after exhausting the list. Until it accepts, all earlier
candidates have failed, by induction on the list position.

For $\Delta^0_0$ and $\Pi^0_1$ syntax use arithmetic with the
relation symbol $<$ defined by $x<y\leftrightarrow\exists z\,(x+Sz=y)$.
The proof predicate in $\Con(\PA)$ uses $0,S,+,\cdot$ and equality.
Section~\ref{sec:interp} explains the proof conversion.

Compile the fixed search to a register machine. Let $\Fail(n,w)$
check that $w$ records a run from input $n$ to rejection, including
the length and codes of the instruction and register sequences.
Using G\"odel's $\beta$-function, the quotients and remainders for
each local check are bounded by terms in the record and indices.
Thus $\Fail$ is bounded even though the search bounds are given
by recursion. Put
\[
       \OK(n)\equiv\neg\exists w\,\Fail(n,w),\qquad
       \Gr\equiv\forall n\,\OK(n).
\]
This gives a $\Pi^0_1$ sentence. In $\PA$, sequence coding gives
a record of the terminating run, and induction on the steps shows
that every valid record follows that run. Hence for $n\ge1$,
\[
              \exists g\,\operatorname{Check}(n,g)\ \longleftrightarrow\
                   \neg\exists w\,\Fail(n,w).
\]

\Needspace{8\baselineskip}
\section{Truth by simultaneous selection}\label{sec:true}
\begin{theorem}\label{th:true}
For every $n$ the search succeeds.
\end{theorem}
\begin{proof}
Zero is accepted by convention. For $n\ge1$ use an ordered graph
on $\NN$ in which every finite subset occurs
cofinally often as an earlier neighbourhood. Number bit positions from zero and put
\[
           \row(d)=\{j:\bit_j(v_2(d+1))=1\},
\]
where $v_2$ is the exponent of $2$ in a positive integer. For $d=0$
this set is empty. For $d>0$ we have $v_2(d+1)\le d$ and each of
its one-bit positions is $<d$.
Given $U$, let $u=\sum_{x\in U}2^x$.
All numbers $d=2^u(2s+1)-1$ give $\row(d)=U$.

Compute \eqref{eq:profile} with every $X_j=\NN$ and denote the result
by $P_r^\infty$. These patterns still have only finitely many possible
values. Start with $B_0=\{0\}$. From $B_i$ form $B_{i+1}$ by retaining
$B_i$ and making the following choices in the infinite graph.
\begin{enumerate}
\item For every $e\in B_i$ and $U\subseteq B_i$ include a vertex
$d>\max B_i$ with $\row(d)=\row(e)\cup U$.
\item For every $p+h<n$, $\aaat\in B_i^p$ and each attained value
$\sigma=P_h^\infty(\aaat,b)$ include the least such $b$ in $\NN$.
\end{enumerate}
For $c=|B_i|$ there are $c2^c\le m_i(n)2^{m_i(n)}$ requests in (i).
The $n(n+1)/2\le n^2$ pairs $(p,h)$ give at most $n^2m_i(n)^n t_n(n)$
choices in (ii). Only the number of retained vertices is
bounded. The original numbers used as vertices may be arbitrarily
large. Restrict the graph to $B_n$. Intersecting both sides of
$\row(d)=\row(e)\cup U$ with $B_n$ gives~\eqref{eq:graph}.

We claim that whenever $p+r\le n$, $\aaat\in B_i^p$ and
$i<j_1<\cdots<j_r\le n$,
\begin{equation}\label{eq:transfer}
 P_r(\aaat;B_{j_1},\ldots,B_{j_r})=P_r^\infty(\aaat).
\end{equation}
This holds at depth zero by restriction. At positive depth every
continuation $b\in B_{j_1}$ has its correct pattern by induction at
base $j_1$. Every pattern attained in $\NN$ already has its least
representative in $B_{i+1}\subseteq B_{j_1}$ by (ii), since
$p+(r-1)<n$. This gives equality in both directions. Finally for
\eqref{eq:min} apply~\eqref{eq:transfer} to $(\aaat,b)$ at $j_0$.
The least representative in $\NN$ is present, and no smaller false
representative can occur. This proves equality for all lists and hence~\eqref{eq:invar}. Relabel
the retained vertices in increasing order.
\end{proof}
This argument uses the full natural numbers at intermediate depths.
For a variable input $n$, evaluating all depths in the standard
model would require a uniform satisfaction predicate. In
Section~\ref{sec:upper} we make the selections in a Henkin model
under the hypothesis $\Con(\PA)$.

\section{How a finite graph rules out a short proof}\label{sec:stage}
We reason in $\PA$ with a witness to $\OK(n)$ for $n\ge1$,
except where we explicitly weaken~\eqref{eq:invar}.
We use a relational language with $0$, $<$ and symmetric adjacency
$E$. Use $x\in_g e$ as an abbreviation for $x<e\land E(x,e)$.
Let $\Th$ consist of the axioms for a strict linear order with least
element $0$, the simple graph axioms, the sentence
\begin{equation}\label{eq:adj}
  \forall e\,\forall x\,\exists d\,\forall z\,
       \bigl(z\in_g d\ \leftrightarrow\ (z\in_g e\lor z=x)\bigr),
\end{equation}
and the least-number scheme in this language, with free parameters
$\aaat$,
\begin{equation}\label{eq:lnp}
 (\exists x\,\varphi(x,\aaat))\ \longrightarrow\
 \exists x\bigl(\varphi(x,\aaat)\land
             \forall y\,(y<x\to\neg\varphi(y,\aaat))\bigr).
\end{equation}
Use open instances as axioms and allow generalization.
The relation $\in_g$ need not be extensional.

\subsection{Evaluation using a list of stages}
For a formula with parameters in $B_i$ supply an increasing list
of later indices of length at least its quantifier rank. Evaluate
atoms in the final graph. Evaluate Boolean connectives classically
with the same list for both branches. Each quantifier ranges over
the set indicated by the first index, with that index deleted for
its matrix. Extra indices at the end are ignored. In particular
negation complements the value for the same list. No prenex
conversion is used.

Here the only terms are variables and $0$. Both quantifiers use
the same domain and their matrices use the same tail.

\begin{lemma}\label{lem:stable}
Let $p$ parameters be given in $B_i$. Suppose the formula has
quantifier rank at most $r$ with $p+r\le n$ and $i+r\le n$.
Its value is independent of the list of $r$ later indices.
It is unchanged on moving the base to any $i'\ge i$ with
$i'+r\le n$, keeping the same parameters.
\end{lemma}
\begin{proof}
Fix the assignment of the free variables to the $p$ tuple slots.
We first compare two tuples of the same arity with any two lists
of the specified length. Equality of the resulting depth-$r$ patterns implies equality
of the values of the formula. Prove this by induction on formula size,
simultaneously for all sufficient depth allowances. Atoms use the matrices, Boolean connectives use the induction
hypothesis with the same allowance, and an existential quantifier tests
whether any child pattern gives true at allowance $r-1$. The child
has one extra entry, to which we redirect the bound variable.
An old slot may thus become unused. Equal sets of children permit
matching in both directions. Universal quantification uses all
children. Repeated entries cause no difficulty.

For $r>0$ the set of child patterns in~\eqref{eq:profile} is exactly
the domain of~\eqref{eq:min} for $h=r-1$. It is independent of the
list by the adjacent-block lemma in Section~\ref{sec:adjacent}. At $r=0$ this is immediate. Finally, a list
after $i'$ is also allowed after $i$.
\end{proof}
Write $\val_i$ for evaluation with consecutive stages after $i$.
The lemma allows a common later list when comparing evaluations
at different bases.

\begin{lemma}\label{lem:axiom}
Every axiom of $\Th$ is true under this evaluation at every base
with sufficient room for its parameters and quantifier rank.
\end{lemma}
\begin{proof}
Universal order and graph axioms follow by restriction. In
\eqref{eq:adj} the two inputs lie in $B_{i+2}$. Take the vertex
in $B_{i+3}$ given by~\eqref{eq:graph} with $U=\{x\}$.
Its neighbourhood is correct even on the final graph.

For~\eqref{eq:lnp} let $h=\qr(\varphi)$ and suppose the antecedent
holds at $i$. The whole instance has rank $h+2$. Thus
$i+h+2\le n$ and $p+h+2\le n$, where $p$ counts the parameters
other than the candidate. In particular $(p+1)+h\le n$.
For the parameters in $B_i$, call a pattern $\sigma$ of $(\aaat,b)$
\emph{positive} if it gives value true to $\varphi(b,\aaat)$ with
the remaining $h$ indices. This is well defined on all realized
patterns by the first part of the proof of Lemma~\ref{lem:stable}.
Take the least among the representatives of \emph{all} positive
patterns in~\eqref{eq:min} for the list $i+1,\ldots,i+h+1$.
Call it $b$. It belongs to $B_{i+1}$ and satisfies the first
conjunct of the consequent.

Now use $i+2,\ldots,i+h+2$ instead. Condition~\eqref{eq:invar}
gives the identical partial map, since $p+h<n$. If any $y<b$ in
$B_{i+2}$ satisfied $\varphi(y,\aaat)$ with the new tail, its
positive pattern would have a representative at most $y$, contrary
to the choice of $b$. This is precisely the second conjunct.
\end{proof}
Both lists are compared at the same base $i$. Thus the proof of
least number uses exactly one comparison of adjacent blocks.
Equality of domains suffices for Lemma~\ref{lem:stable}.

\smallskip\noindent
\textbf{Why the first vertex matters.}
For this example require only equality of domains in~\eqref{eq:invar}.
Take $n=2$ and $B_1=\{0,b,c\}$ with $0<b<c$,
$\row(b)=\varnothing$ and $\row(c)=\{0\}$. In $B_2$ insert
$a$ with $0<a<b$ and $\row(a)=\varnothing$, and add above $c$
one vertex $d_U$ with $\row(d_U)=U$ for each $U\subseteq B_1$,
in any order. These twelve vertices satisfy~\eqref{eq:graph}.
At the first step $b,c$ realize the two subsets of $\{0\}$.
At the second, $\row(e)\cup U\subseteq B_1$ for every request,
so $d_{\row(e)\cup U}$ works.
Only $i=h=0$ and $p=0,1$ occur in~\eqref{eq:invar}. With at most
the parameter $0$, both stages realize exactly three atomic types,
namely zero and the two possibilities for adjacency to zero at a
positive vertex. Yet the first positive non-neighbour changes from
$b$ to $a$. For $\varphi(x)\equiv 0<x\land\neg E(0,x)$ the
antecedent of~\eqref{eq:lnp} holds at base zero. Its consequent
fails, since $b$ is the only witness in $B_1$ and $a$ is a
smaller witness in $B_2$.

\Needspace{10\baselineskip}
\subsection{Uniform soundness for bounded derivations}
\begin{proposition}\label{prop:conT}
$\PA\vdash\Gr\to\Con(\Th)$.
\end{proposition}
\begin{proof}
Use a Hilbert calculus with propositional axioms, the two
universal schemes displayed below, reflexivity and equality
substitution, modus ponens and generalization. All substitutions
are capture-free, and $\exists$ is dual to $\forall$. Terms here are
variables or $0$. Take a purported proof of a contradiction in
$\Th$ with $L$ lines. After expanding abbreviations let $\nu$ count
the distinct variable symbols in the proof, free or bound, and
let $q$ be the larger of $4$ and the maximum quantifier rank of
its lines. Take a graph supplied by $\Gr$ at
\[
                           n=q+\max\{\nu,L\}.
\]
Initially an assignment for any premises, conclusion and
substituting term uses at most $\nu$ slots. With $p$ slots and
remaining depth allowance $r\le q$ we start with $p+r\le\nu+q\le n$.
Passing a quantifier replaces $(p,r)$ by $(p+1,r-1)$, preserving
the sum. Boolean steps preserve both entries. A least-number
instance of matrix rank $h$ has $h+2\le q$. At any base $i\le L$
we have $i+q\le n$. Every shift by one in a logical axiom below
starts at $i\le L-1$, leaving room for rank $q$ at $i+1$.

For line $\ell$ ($1\le\ell\le L$) prove by induction that
$\val_i$ of the line is true at every $0\le i\le L-\ell$ for all assignments from
$B_i$. Earlier lines are available at these bases. The nonlogical
axioms are covered by Lemma~\ref{lem:axiom}. Propositional laws
hold since the same list is used for both Boolean branches.
The other steps need the following checks.
\begin{itemize}
\item In $\forall x\,A\to A[t/x]$, take $t=0$ if $x$ is not free
in $A$. This leaves the instance unchanged. Otherwise any variable
in $t$ occurs in $A[t/x]$. Thus no extra variable slot is needed,
and the term value lies in $B_i\subseteq B_{i+1}$. Instantiation gives $A$ at
$i+1$ with that value. Lemma~\ref{lem:stable} transfers back to $i$.
To justify substitution, for any fixed admissible list $\jj$
and assignment $\alpha$ we have
\[
  \val_{\jj}(A[t/x],\alpha)
    =\val_{\jj}\bigl(A,\alpha[x\mapsto t^\alpha]\bigr),
\]
where the subscript now specifies the whole list. This follows by
induction on $A$. Atoms use the assigned values and Boolean steps
keep the list. A binder for $x$ overrides the assignment to $x$.
At any other binder through which substitution passes, its variable
is fresh for $t$ by capture avoidance. Updating that variable leaves
$t^\alpha$ unchanged, and both sides use the same domain and tail.
Equal terms thus give the same evaluation, proving equality
substitution. Reflexivity holds at every base.
\item In $\forall x(A\to B)\to(A\to\forall x B)$ with $x$ absent
from the free variables of $A$, truth of $A$ at $i$ transfers to
$i+1$, independently of the value given to $x$. Apply the premise
there to every member of $B_{i+1}$.
\item For modus ponens extend an assignment on the conclusion to
the union of the free variables of the premises by assigning zero
to any omitted variables. Both premises hold at $i$. Evaluation of
the conclusion is independent of the extra variables.
\item For generalization from line $k<\ell$, the inequality
$i+1\le L-\ell+1\le L-k$ makes the earlier line available
at $i+1$ for every extension of the assignment. This is exactly
the universal clause at $i$. Existential quantification can be
taken as dual to universal quantification.
\end{itemize}
Thus a final line $0\ne0$ must hold at base zero, which is impossible.
All evaluations above are finite tables. For a coded proof, form
tables for its subformulas, assignments and index lists by recursion
on formula size. The graph, lists, assignments and Boolean evaluations
are coded by primitive recursion from the proof and graph codes.
The inductions on formula size and line number are arithmetical
inductions in $\PA$. They apply to every internal code of a
purported proof, including codes of nonstandard length in a model
of $\PA$.
\end{proof}

\Needspace{15\baselineskip}
\section{Arithmetic inside the graph theory}\label{sec:interp}
With $\in_g$ as membership, the empty row of $0$ and
\eqref{eq:adj} give adjunctive set theory. Szmielew and Tarski
announced an interpretation of Robinson arithmetic $\mathsf Q$
in a weak set theory with extensionality for sets. Collins and
Halpern \cite{CH} published a proof. For $\mathsf Q$ in adjunctive
set theory without extensionality see Visser \cite{Visser}.
Here the order and least-number scheme give induction on a
definable initial segment. We give the interpretation explicitly
to obtain a uniform transformation of proof codes.

\begin{proposition}\label{prop:interp}
There is a fixed interpretation of $\PA$ in $\Th$. In particular
$\PA\vdash\Con(\Th)\to\Con(\PA)$.
\end{proposition}
\begin{proof}
Before interpreting an arithmetic proof, expand each arithmetic
atom $s<t$ as $\exists z\,(s+Sz=t)$ with $z$ fresh. The defining
axiom becomes a logical equivalence of a formula with itself, and
induction becomes induction for the expanded matrix. This gives
a primitive recursive proof conversion verified in $\PA$ by
induction on proof lines. The reverse inclusion of proofs is
immediate. The complexity assertion in Section~\ref{sec:code}
concerns the syntax before expansion. In $\Th$ the symbol $<$
denotes the given graph order.

Work first in $\Th$.
Write $[e]=\{z:z\in_g e\}$, with each equality
of rows expanded as a universal pointwise equivalence. We have
$[0]=\varnothing$, and~\eqref{eq:adj} permits adding any one vertex.

\smallskip\noindent
\textbf{The successor domain.}
Adjoining $x$ to $[0]$ gives a vertex above $x$. Apply
\eqref{eq:lnp} to $x<y$, with $x$ fixed, and denote the least
$y$ above $x$ by $Sx$. Write $\Succ(x,y)$ for
$x<y\land\neg\exists z\,(x<z\land z<y)$ and put
\[
 J(x)\ \equiv\ \forall y\le x\,
       (y=0\lor\exists z\,\Succ(z,y)).
\]
This initial segment contains $0$. If $J(x)$, the only new point
up to $Sx$ is $Sx$ itself, with predecessor $x$. Thus $J$ is closed
under successor, and each positive member has a predecessor in $J$.
Successor is injective by linearity and omits zero. For any graph
formula $\psi(x)$ with parameters, apply~\eqref{eq:lnp} to
$J(x)\land\neg\psi(x)$. If the base and successor step hold on $J$,
a least counterexample would be positive and its predecessor
would satisfy $\psi$. This proves induction on $J$.

\smallskip\noindent
\textbf{Coding pairs without extensionality.}
Say that $c$ codes $(x,y)$ if some $s,t$ satisfy
\[
          [s]=\{x\},\qquad [t]=\{x,y\},\qquad [c]=\{s,t\}.
\]
Repeated adjunction gives such vertices. A given $c$ determines
its coordinates uniquely. The intersection of the rows of its
members is $\{x\}$ and their union is $\{x,y\}$. If the union is
a singleton then $y=x$. The code itself need not be unique. Put
\[
       R_e(x,y)\ \equiv\ \exists c\in_g e\
                      (c\text{ codes }(x,y)).
\]
Then $R_0$ is empty, and adjoining such a $c$ to $[e]$ gives a
vertex whose relation is exactly $R_e\cup\{(x,y)\}$.

\smallskip\noindent
\textbf{Recursion on $J$.}
Let $\Delta(i,v,w)$, possibly with parameters, define a total
single-valued update on $J$ with output $w$. For $u,b\in J$ a
trace from $u$ to index $b$ is a relation $R_e$ which is the
graph of a function from $\{i\in J:i\le b\}$ into $J$, with
$R_e(0,u)$ and
\[
        \Delta(i,v,w)\qquad
        \text{whenever }i<b,\ R_e(i,v),\ R_e(Si,w).
\]
No other pairs are allowed. These conditions are first order, with
$S$ expanded by $\Succ$. A trace to zero is obtained by adjoining
a code of $(0,u)$ to $[0]$. Given a trace to $b$ with last value
$v$, take the unique update $w$ at $(b,v)$ and adjoin a code of
$(Sb,w)$. Induction on $J$ gives traces to every $b\in J$.
Two traces from $u$ agree on their common domain, since a least
disagreement is excluded at zero by initialization and at a
successor by uniqueness of the update.

Use the last value of a trace starting at $a\in J$ with update
$v\mapsto Sv$ to define $a+b$. This proves totality and uniqueness
of addition on $J$. Consequently the update $v\mapsto v+a$ is
total and single-valued on $J$, and a trace starting at zero
with this update defines $a\cdot b$. Initialization, extension
and uniqueness give
\[
 a+0=a,\quad a+Sb=S(a+b),\qquad
 a\cdot0=0,\quad a\cdot Sb=(a\cdot b)+a .
\]
All auxiliary witnesses for pairs and traces range over the
ambient graph. Only the arithmetic variables are restricted to $J$.

\smallskip\noindent
\textbf{Values and substitution.}
Let $V_t(u)$ express that $t$ has value $u$.
For variables and zero use $u=t\land J(u)$. For a function symbol
$f$ with defining graph $\mathcal R_f$ use fresh variables and put
\[
 V_{f(\bar t)}(u)\ \equiv\
   J(u)\land\exists\bar v\,\bigl(\bigwedge_i V_{t_i}(v_i)
                                      \land\mathcal R_f(\bar v,u)\bigr).
\]
Assuming $J$ of all free variables of $t$, we derive
$\exists!u\,V_t(u)$ by induction on the term. In the compound
case choose values of the immediate subterms and apply totality
of $\mathcal R_f$. Any second choice agrees first on the subterm
values and then on the output. Translate $s=t$ by
$\exists u\,(V_s(u)\land V_t(u))$. Commute the translation
$A\mapsto A^I$ with Boolean connectives and translate
$\forall x\,A$ by $\forall x\,(J(x)\to A^I)$.

For fresh $u$, under the guards for the variables of $t$ and
the free variables of $A$ other than $x$, we derive
\[
 V_t(u)\ \longrightarrow\
        \bigl((A[t/x])^I\leftrightarrow A^I[u/x]\bigr).
\]
For the term induction, under the corresponding guards and for
fresh $w$, first derive
\[
 V_t(u)\ \longrightarrow\
       \bigl(V_{s[t/x]}(w)\leftrightarrow V_s(w)[u/x]\bigr).
\]
At $s=x$, $V_t(u)$ gives $J(u)$ and uniqueness gives
$V_t(w)\leftrightarrow w=u$. The other leaves
are unchanged and the compound case substitutes the equivalences
for the immediate subterms in the displayed definition. This
gives the atomic step for formulas. Boolean steps are propositional.
At a quantifier binding $x$ there is no substitution. Otherwise
rename its variable $y$ away from $u$ and the variables of $t$.
The guard $J(y)$ supplies the extra hypothesis for the matrix,
and $V_t(u)$ is independent of $y$, so the equivalence passes
through the relativized quantifier.

\smallskip\noindent
\textbf{Translating proofs.}
Use a fixed order of the free variables in each guard. For a
canonical translation, traverse the formula from left to right,
choosing auxiliary variables successively above all variable
indices of the input. When two constructions differ in bound
names, rename corresponding binders on both sides to common fresh
variables. For example, for fresh $z$ derive
$\forall y\,B\leftrightarrow\forall z\,B[z/y]$ by instantiation
and generalization in each direction. Lift these equivalences
through the enclosing connectives and quantifiers. This procedure
is primitive recursive on the formula and supplies actual proofs
of the required changes of names.

For each open line $A$ derive
$(\bigwedge_{x\in{\rm FV}(A)}J(x))\to A^I$, omitting an empty guard.
Extra guards may be inserted. The propositional axioms translate
under a common guard. For instantiation choose the value of the
term and apply substitution. If $x$ is absent from the free variables
of the matrix, take $t=0$ as in Proposition~\ref{prop:conT}, so that
$J(0)$ suffices. The same argument with a common value
proves equality substitution, and totality gives reflexivity.
Universal distribution follows by moving the antecedent independent
of $x$ past the quantifier guarded by $J(x)$. For modus ponens use
the union of the guards, then instantiate variables missing from
the conclusion by $0$ and use $J(0)$. For generalization in $x$,
move $J(x)$ to the consequent of the remaining guards and generalize
there, inserting the guard if $x$ was unused.

The finitely many arithmetic axioms apart from induction have the
fixed derivations above. For an induction matrix $\varphi$, use
the least-counterexample argument with $\psi=\varphi^I$ under
the parameter guards. Substitution at zero and at successor identifies
the translated base and step. Generalize over any universally
closed parameters. All these derivations are built by primitive
recursion on terms, formulas and proof lines, taking fresh variables
above the indices used so far. The inductions just given verify
in $\PA$ that each appended derivation has the prescribed guarded
conclusion. A last line $0\ne0$ translates to the denial of
$\exists u\,(V_0(u)\land V_0(u))$, contradicted by $J(0)$.
Appending this fixed contradiction gives the claimed transformation
of proof codes.
\end{proof}
Propositions~\ref{prop:conT} and~\ref{prop:interp} give
$\PA\vdash\Gr\to\Con(\PA)$.

\section{The converse over PA}\label{sec:upper}

We now carry out the selection of Section~\ref{sec:true} in
$\PA+\Con(\PA)$. A Henkin model supplies the vertices, their order
and the interpretation of the formulas specifying their patterns.
The surrounding arithmetic codes the formulas, the lists of vertices
and the stages. All inductions on these codes take place in the
surrounding arithmetic, including when $n$ is nonstandard.

\subsection{Satisfaction in a Henkin model}
Fix a theory $\mathsf U$ in a finite first-order language with
equality and a constant $0$. Its primitive recursive axiom predicate
includes a check for sentencehood. We use the arithmetized
completeness theorem in the full-model formulation of
\L{}e\l{}yk \cite[Definition~2.13 and Theorem~2.21]{Lel}.
See also Enayat, \L{}e\l{}yk and Wcis\l{}o \cite{ELW}.
We spell out the instance we need. The axiom predicate is
provably $\Delta_1$ in $\PA$, so the fixed $\Delta_1$ instance
gives, in $\PA+\Con(\mathsf U)$, a $\Delta_2$ full model
$\mathcal H$ of $\mathsf U$. The complexity index is independent
of the chain length $n$. For our fixed finite signature one uses
the corresponding symbol interpretations and atomic clauses.

Thus arithmetic formulas define the domain, the interpretations
of the symbols and a relation $\operatorname{Sat}_{\mathcal H}(a,b)$
on internal formula codes $a$ and coded assignments $b$. We use
numbers as names for elements, taking the least numerical
representative if names are identified. The numerical order on
names need not agree with an order interpreted in $\mathcal H$.
The relation satisfies the Tarski clauses for \emph{all} internal
codes and holds for every sentence passing the axiom test.
Assignments are restricted to the free variables of the formula
being evaluated. Induction on term and formula codes in the
surrounding $\PA$ gives the substitution property. At a quantifier
one updates the bound variable, renaming it first when necessary
to avoid capture. These inductions are available because the
satisfaction relation for $\mathcal H$ is arithmetically defined.

We take arithmetic axioms with their universal closures. An open
axiom follows by successive instantiations and its closure by
successive generalizations. Both conversions are primitive recursive
and verified in $\PA$ by induction on the variable list.

\subsection{Selecting representatives uniformly}
Theorem~\ref{th:final} uses the assertion about the full maps.
We include the assertion about domains for the companion paper,
since it isolates the step that needs no graph-order minima.

\begin{lemma}[Henkin selection]\label{lem:selection}
Suppose fixed formulas of $\mathsf U$ define on its whole domain
a linear order with least point $0$ and a simple graph. Suppose
$\mathsf U$ proves these facts, adjunction~\eqref{eq:adj} and
\begin{equation}\label{eq:copy}
   \forall e\,\forall t\,\exists d\,
   \bigl(t<d\land\forall z\,(z\in_g d\leftrightarrow z\in_g e)\bigr).
\end{equation}
Then $\PA+\Con(\mathsf U)$ proves that for every $n\ge1$ there is
a chain satisfying \eqref{eq:graph} and the size bound \eqref{eq:m}
with equal domains in~\eqref{eq:invar}.

In the same theory, equality of the partial maps follows under the
following additional hypothesis on the full model $\mathcal H$.
For every internal code of a formula $\varphi(\bar x,y)$ of the
original language of $\mathsf U$ and every coded tuple $\aaat$ of
parameters, the class
\[
  \{b\in\mathcal H:
     \operatorname{Sat}_{\mathcal H}(\ulcorner\varphi\urcorner,(\aaat,b))\}
\]
has a least element in the graph order whenever it is nonempty.
It suffices to assume this for the characteristic formulas
$\chi_{p+1,h,z}$ below, uniformly in $n,p,h,z$.
\end{lemma}
\begin{proof}
Work in $\PA+\Con(\mathsf U)$. Fix $n\ge1$, possibly nonstandard.
The codes $\chi_{p,r,z}$ below depend on this $n$. For $p+r\le n$ and
$z<t_r(n)$ construct codes of formulas $\chi_{p,r,z}(\bar x)$
in the language of $\mathsf U$. At depth zero conjoin the
signed entries of the three matrices given by $z$, using the
fixed definitions of the relations. A nonzero padding bit gives
$0\ne0$. At the next depth put
\[
 \chi_{p,r+1,z}(\bar x)=
   \chi_{p,0,z\bmod 2^{\ell_n}}(\bar x)\land
   \bigwedge_{w<t_r(n)}
    \bigl(\exists y\,\chi_{p+1,r,w}(\bar x,y)\bigr)^{\epsilon_w},
 \qquad \epsilon_w=\bit_{\ell_n+w}(z),
\]
where exponents one and zero mean affirmation and negation.
Use $x_1,\ldots,x_p$ for the free slots and $y=x_{p+1}$,
renaming bound variables in the fixed definitions beyond $x_n$.
An assignment supplies all displayed slots. Unused slots have
no effect, for example when a padding bit gives $0\ne0$.
The depth counts graph extensions, irrespective of the complexity
of these definitions.

This is primitive recursion on tables of formula codes. For
each depth run through the eligible arities and integers in order,
appending one signed conjunct at a time to an initial tautology.
Induction on the number appended verifies that the conjunction
holds precisely when all processed tests have the indicated signs.
We show by induction on depth that each tuple satisfies exactly
one code. The atomic matrices determine the code at depth zero.
For the step, fix $\aaat$ and put
\[
 D(w)\ \equiv\ \exists b\in\mathcal H\
  \operatorname{Sat}_{\mathcal H}
        (\ulcorner\chi_{p+1,r,w}\urcorner,(\aaat,b)).
\]
For each $k\le t_r(n)$ there is a unique $u_k<2^k$ whose bit at
each $w<k$ records $D(w)$. Start with $u_0=0$ and add $2^k$
to $u_k$ if $D(k)$ holds, leaving it unchanged otherwise.
This is induction for a fixed arithmetic predicate, even though
the quantifier over names in $D$ is unbounded. If $a$ is the
atomic code, the conjunction just verified gives precisely
$a+2^{\ell_n}u_{t_r(n)}$ as the satisfied code below $t_{r+1}(n)$.

Start with $B_0=\{0^{\mathcal H}\}$. For each $e\in B_i$ and coded
$U\subseteq B_i$, adjoin the elements of $U$ one at a time by
\eqref{eq:adj}, starting with $e$. After $k$ adjunctions the row
is the original row together with the first $k$ elements. Copy
the resulting row above $\max B_i$ by~\eqref{eq:copy}, retaining
only the copy. For each $p+h<n$, $\aaat\in B_i^p$ and $z<t_h(n)$,
select a name $b$ satisfying $\chi_{p+1,h,z}(\aaat,b)$ whenever
one exists. Use the least numerical name for the domain assertion,
or the canonical name of the graph-order minimum under the
additional hypothesis.

Each instruction uses an arithmetic predicate. Induction on
the number of instructions gives a coded list of answers by
appending a name or an absence flag. The same argument supplies
the intermediate names in the adjunction step. Adjoin the
retained answers to $B_i$ and remove repetitions. A copy above
$\max B_i$ guarantees strict growth. With $c=|B_i|$, the $c2^c$
row requests and at most $n^2c^n t_n(n)$ pattern requests give
\eqref{eq:m}. Induction on $i$ gives the entire chain. No bound
on the names is needed.

The same list induction records the order and adjacency of all
pairs in $B_n$. The row equations persist by intersection with $B_n$.
For $\aaat\in B_i^p$, $p+r\le n$ and $i<j_1<\cdots<j_r\le n$,
the finite pattern $P_r(\aaat;B_{j_1},\ldots,B_{j_r})$ has
the unique code satisfied in $\mathcal H$. At zero use restriction.
For $r>0$ every child in $B_{j_1}$ has its correct code by
induction at $j_1$, and every realized child code has a witness
in $B_{i+1}\subseteq B_{j_1}$ since $p+r-1<n$.
Apply this also to $(\aaat,b)$ at $j_0$ in~\eqref{eq:min}.
All realized candidate codes occur already in $B_{i+1}$,
and when minima were selected each actual minimum is present
and no smaller candidate can have its code. Sorting the final
list by graph order and relabelling proves both assertions.
\end{proof}

\Needspace{10\baselineskip}
\begin{theorem}\label{th:final}
$\PA\vdash\Gr\leftrightarrow\Con(\PA)$.
\end{theorem}
\begin{proof}
Propositions~\ref{prop:conT} and~\ref{prop:interp} give the forward
implication. For the converse use Lemma~\ref{lem:selection}
with $\mathsf U=\PA$, the arithmetic order and the bit graph
of Section~\ref{sec:true}. We give the arithmetic verification of the graph
axioms required there. Put $w(e)=v_2(e+1)$ and define adjacency
for $x<e$ by $\bit_x(w(e))=1$, extending symmetrically and omitting
loops. In $\PA$, if $\bit_x(w(e))=1$, then
$x<2^x\le w(e)\le e$. Thus the row of $e$ consists exactly of the
positions of the set bits of $w(e)$. In particular the row of $0$
is empty.

For a copy take $u=w(e)$. For adjunction of $x$ take $u=w(e)$
if bit $x$ is already set and $u=w(e)+2^x$ otherwise. In the
latter case no carry occurs, so all other bits are unchanged.
Given any bound $t$, put $d=2^u(2t+3)-1$. Then $d>t$ and
$w(d)=u$ since $2t+3$ is odd. This proves~\eqref{eq:copy}
and~\eqref{eq:adj}. The calculations use only the recursions for
powers of two and division with remainder, all provable in $\PA$.

\Needspace{23\baselineskip}
We verify the minimum hypothesis for every internal arithmetic
formula code $\varphi(y,\bar x)$. With $u,z$ fresh put
\[
  \theta(u,\bar x)\ \equiv\
  \bigl(\exists y<u\,\varphi(y,\bar x)\bigr)\ \longrightarrow\
  \exists y<u\,\bigl(\varphi(y,\bar x)\land
                  \forall z<y\,\neg\varphi(z,\bar x)\bigr).
\]
In the surrounding $\PA$, expand order and the fixed graph
definitions and form the universal closure of induction on $u$
for this matrix. The axiom test accepts the resulting code for
every input formula code. Hence $\mathcal H$ satisfies that
sentence. Only now assign values to $\bar x$. Induction on the
coded universal prefix gives the instance at any such assignment.
By substitution, the base and successor formulas evaluate $\theta$
at $0$ and at the successor of the assigned value of $u$.
This argument includes nonstandard matrix codes.

Fix the assignment $\aaat$ and write $P(b)$ for
$\operatorname{Sat}_{\mathcal H}(\ulcorner\varphi\urcorner,(b,\aaat))$.
The order in $\mathcal H$ is linear and satisfies
\[
        \neg(y<0),\qquad y<Sy,\qquad
        y<Su\ \longleftrightarrow\ (y<u\lor y=u).
\]
Their universal closures and the order laws are fixed theorems
of $\PA$, so $\mathcal H$ satisfies them by soundness for their
fixed proofs. The Tarski clauses now give $\theta(0,\aaat)$
vacuously. Suppose $\theta(u,\aaat)$ holds. If some $b<u$
satisfies $P$, the least such $b$ still works below $Su$.
If none lies below $u$, either there is no witness below $Su$
or $u$ itself is the least one. This proves the step for every $u$ in $\mathcal H$.
The induction axiom just verified in $\mathcal H$ therefore gives
$\theta(u,\aaat)$ for every $u$ there. Taking $u=Sb$ for any
witness $b$ gives a minimum among all witnesses, since every
element smaller than the selected one also lies below $Sb$.

In particular this applies to every characteristic formula in
Lemma~\ref{lem:selection}. The resulting chain passes the search
of Section~\ref{sec:code} for $n\ge1$, and zero is accepted by
convention.
\end{proof}

By G\"odel's second incompleteness theorem
\cite[Theorem~6.3]{KT}, consistency of $\PA$ suffices for $\PA\nvdash\Gr$. For $\PA\nvdash\neg\Gr$ one
may use $\Sigma^0_1$-soundness and Theorem~\ref{th:true}.
More precisely, by Theorem~\ref{th:final}, the latter
unprovability is equivalent in the metatheory to consistency
of $\PA+\Con(\PA)$.

\Needspace{10\baselineskip}
\section*{Acknowledgements}
The author acknowledges support from the Research Foundation\,--\,Flanders
(FWO) under project~G0ABD26N. He also thanks Anthropic for
support through its AI for Science program and the Claude Team plan
for scientists, and OpenAI for support through ChatGPT for Scientists.

The author used ChatGPT extensively to develop the arguments,
draft and revise the manuscript, and check the finite examples.
Claude's comments led to a shorter proof of the converse and a more
explicit account of the interpretation of arithmetic.

\end{document}